\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.18in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\sub}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\title{Uncovered measure in random prime-grid coverings}
\author{Zac Burton}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
For each prime $p$, choose $a_p$ independently and uniformly from
$\{0,\ldots,p-1\}$. For fixed $c>0$, we show that the length of the subset
of $[0,1]$ left uncovered by the intervals of radius $c/p$ about $a_p/p$,
$Q<p\le R$, is almost surely asymptotic to $(\log Q/\log R)^{2c}$
as $Q\to\infty$, uniformly in $R\ge Q$. We bound the expected maximal
relative error for the corresponding finite product by $O_c(1/\log Q)$.
The proof estimates the drift of a normalized process by counting the
endpoints of earlier intervals that remain exposed.
\end{abstract}

\section{Introduction}
Hauke and Kowalski \cite[Remark 4.1]{HK} ask about lower bounds for the
measure left uncovered by rational approximations with chosen numerators.
Their Lemma 4.3 gives an upper bound in expectation in the random model.
We consider the random case when the lower cutoff tends to infinity.

Choose one point uniformly from each grid
$\{0,1/p,\ldots,(p-1)/p\}$, independently over primes $p$.
Draw a closed interval of radius $c/p$ around each chosen point.
If we use only primes between two cutoffs, how much of $[0,1]$ remains?

The natural guess is to multiply the fractions $1-2c/p$ left by successive deletions.
There are two reasons to hesitate. Some intervals stick out of $[0,1]$.
And even away from the boundary, two points can have different chances of
being covered by the next grid. We show that the product predicts the remaining
length with small \emph{relative} error, even when the product itself is very small.

\begin{theorem}
Fix $c>0$ and put $\kappa=2c$. Write $a_p$ for the chosen numerator.
For real $R\ge Q>\kappa$ define
\[
 F_{Q,R}=\lambda\left([0,1]\setminus
 \bigcup_{Q<p\le R}\left[\frac{a_p-c}{p},\frac{a_p+c}{p}\right]\right),
 \qquad V_{Q,R}=\prod_{Q<p\le R}(1-\kappa/p),
\]
where $\lambda$ denotes length. Throughout, $p,q,r$ in prime sums and products range over primes.
For sufficiently large $Q$,
\begin{equation}
 \E\sup_{R\ge Q}\left|F_{Q,R}/V_{Q,R}-1\right|\ll_c 1/\log Q.
\end{equation}
On one event of probability one for this fixed $c$, as $Q\to\infty$,
\[
 \sup_{R\ge Q}\left|F_{Q,R}/V_{Q,R}-1\right|\to0,\qquad
 \sup_{R\ge Q}\left|F_{Q,R}(\log R/\log Q)^\kappa-1\right|\to0.
\]
\end{theorem}
The symbol $\ll_c$ allows a constant depending only on $c$.

\sub{An example.} Take $c=1/2$. Each point except for a null set belongs to
one possible cell, apart from the strip $(1-1/(2p),1]$ where no cell reaches.
Every earlier prime $q<p$ left this strip untouched because its rightmost cell
ends at $1-1/(2q)$. If the surviving length is $f$, the next expected loss
is therefore $(f-1/(2p))/p$. The difference from $f/p$ is tiny.
For a general radius, controlling this difference takes most of the proof.

Normalized survivor martingales appear in work on random coverings
\cite[Theorem 3.1]{FK} and random sieves \cite[Lemma 5.3]{BFT}.
Here the normalized length has a small conditional bias. Section~2 isolates
that bias. Section~3 bounds the expected number of surviving components,
which controls the bias for nonintegral $2c$. Section~4 sums the errors
and proves (1). Section~5 deduces the almost-sure assertions.

\section{Conditional drift and variance}
Fix $Q>2\kappa+2$ and reveal the numerators in increasing prime order above $Q$.
Subscripts $-$ and $p$ denote the stages just before and just after prime $p$.
Write $U$ for the surviving set before $p$, so $F_-=\lambda(U)$.
Expectations $\E_-$ condition on the earlier choices. The number of possible
numerators that cover $x$ is
\[
 g_p(x)=\#\{0\le a<p:\ a\in\mathbb Z,\ |px-a|\le c\}.
\]
Each is chosen with probability $1/p$. Integrating over $U$ gives
\begin{equation}
 \E_- F_p=(1-\kappa/p)F_-+\delta_p,\qquad
 \delta_p=\frac1p\int_U(\kappa-g_p(x))\,dx. 
\end{equation}
The actual loss $Z=F_--F_p$ lies between zero and $\kappa/p$.
Since $g_p\le\lfloor\kappa\rfloor+1$, we have $\E_- Z\ll_c F_-/p$. Thus
\begin{equation}
 \Var_-(F_p)\le \E_- Z^2\le(\kappa/p)\E_-Z\ll_c F_-/p^2. 
\end{equation}

\sub{What to subtract.} Put $X_p=F_p/V_p$. Dividing (2) by
$V_p=(1-\kappa/p)V_-$ yields $\E_-X_p=X_-+\delta_p/V_p$.
Define
\[
 D_R=\sum_{Q<p\le R}\delta_p/V_p,\qquad M_R=X_R-D_R.
\]
Then $M_R$ is a martingale starting at $1$. Indeed its increment is
$(F_p-\E_-F_p)/V_p$. We will control the bias by bounding
$D^*=\sum_{p>Q}|\delta_p|/V_p$ and the fluctuations by summing (3).

\sub{Where the bias comes from.} On the full integer grid put
$g(y)=\#\{a\in\mathbb Z:|y-a|\le c\}$. This function has period one.
Its average over a period is $\kappa$, by summing the lengths of the pieces
of $[-c,c]$ in successive unit intervals. On any interval of $x$,
whole periods of $g(px)-\kappa$ integrate to zero. The remaining piece has
length less than $1/p$ and bounded height. Replacing $g(px)$ by $g_p(x)$
only affects strips of total length $O_c(1/p)$ near $0$ and $1$.
If $U$ has $m_p$ components, (2) now gives
\begin{equation}
 |\delta_p|\ll_c (1+m_p)/p^2. 
\end{equation}
When $\kappa$ is an integer, $g=\kappa$ almost everywhere and the $m_p$
term disappears. Otherwise we need to know how many components remain.

\section{Exposed endpoints}
Suppose $\kappa=k+\beta$ with $k=\lfloor\kappa\rfloor$ and $0<\beta<1$.
Define
\[
 W_p=\prod_{Q<r<p}(1-k/r),\qquad \pi(p)=\#\{q\le p:q\text{ prime}\}.
\]
\begin{lemma}With the notation above,
\begin{equation}
 \E m_p\ll_c 1+\pi(p)W_p. 
\end{equation}
\end{lemma}\begin{proof}Each deletion can create at most one extra component. This proves (5)
when $k=0$. For $k\ge1$ we need the saving $W_p$.

\sub{Follow one endpoint.} Each component has a distinct left endpoint.
Apart from $0$, it must be an endpoint $x=(a_q\pm c)/q$ in $(0,1)$
of some earlier deletion, $Q<q<p$. It cannot lie strictly inside any other
earlier deletion. We bound the probability of this necessary condition.

Condition on $a_q$. Set $d(x)=\min(x,1-x)$ and
$T=\max(Q,(c+2)/d(x))$. For every prime $T<r<p$ other than $q$,
the open interval $(rx-c,rx+c)$ contains at least $k$ integers because
its length is strictly greater than $k$. All are legal numerators since
$rd(x)>c+2$. Each gives strict coverage. Independence therefore bounds the
probability that $x$ remains visible by
\[
 \prod_{\substack{T<r<p\\r\ne q}}(1-k/r)
 \ \ll_c\ W_p\left(\frac{\log T}{\log Q}\right)^k .
\]
Indeed, restoring $q$ costs at most a factor two and the reciprocal product
through $T$ is bounded by (6) below. This still works if $T\ge p$.

\sub{Averaging over the grid.} For each sign, let
$\eta=\operatorname{dist}(c,\mathbb Z)>0$. Split the interior candidates
at $1/2$, assigning a tie to one side. On each side, sort by increasing
distance to the nearest boundary. The first distance is at least $\eta/q$,
and successive distances differ by at least $1/q$. The $j$th is therefore
at least $\eta j/q$.

For $Q\ge e$ the factor $(\log T/\log Q)^k$ is bounded by
$h(j/q)$, where $h(t)=(1+\log((c+2)/(\eta t)))^k$. Its average contribution
on each side, including the $1/q$ probability of each numerator, is at most
\[
 \frac1q\sum_{j=1}^q h(j/q)\le\int_0^1h(t)\,dt<\infty.
\]
Here $h$ decreases, and $t=e^{-u}$ gives exponential decay in the integral.
Each earlier prime thus contributes $O_c(W_p)$ in expectation. Summing proves (5).\end{proof}

\section{Proof of the maximal estimate}
For fixed $a\ge0$, Mertens' product theorem gives
\begin{equation}
 \prod_{Q<r\le t}(1-a/r)
 =(\log Q/\log t)^a(1+o(1)) \quad\text{uniformly for }t\ge Q\to\infty. 
\end{equation}
Indeed $\log(1-a/r)-a\log(1-1/r)=O_a(r^{-2})$, whose tail tends to zero.
For $a=1$, the ratio of the two sides without the error factor is $H(t)/H(Q)$,
where $H(s)=\log s\prod_{r\le s}(1-1/r)$ tends to a positive constant.
This proves uniformity. Hence $V_p^{-1}\ll_c(\log p/\log Q)^\kappa$
and, in the nonintegral case, $W_p/V_p\ll_c(\log p/\log Q)^\beta$.

\sub{Two sums.} Put $L_j=\log(2^jQ)$ for $j\ge0$. By Chebyshev's bound
$\pi(t)\ll t/\log t$, the block $(2^jQ,2^{j+1}Q]$ contains $O(2^jQ/L_j)$
primes. On it $\log p$ is between $L_j$ and $2L_j$. Thus
\[
 S=\sum_{p>Q}\frac1{p^2V_p}
 \ll_c\sum_{j\ge0}\frac{(L_j/L_0)^\kappa}{2^j Q L_j}
 \ll_c\frac1{Q\log Q},
\]
since $L_j/L_0\le 1+j$. For nonintegral $\kappa$, a second application of
Chebyshev's bound, this time to $\pi(p)$, gives
\[
 \sum_{p>Q}\frac{\pi(p)W_p}{p^2 V_p}
 \ll_c L_0^{-\beta}\sum_{j\ge0}L_j^{\beta-2}\ll_c\frac1{\log Q}.
\]
The last sum is bounded by its initial term plus
$\int_0^\infty(L_0+t\log 2)^{\beta-2}\,dt=L_0^{\beta-1}/((1-\beta)\log 2)$.
This is where $\beta<1$ matters. By (4), (5) and Tonelli,
$\E D^*\ll_c 1/\log Q$. For integral $\kappa$, (4) gives $D^*\ll_c S$ directly.

\sub{The random part.} Since $\E M_-=1$, we have
$\E F_-=V_-(1+\E D_-)\ll_c V_p$, using $V_-\le2V_p$.
Distinct martingale increments are orthogonal by conditioning on the past
of the later increment. For any finite horizon $B$, (3) yields
\[
 \E|M_B-1|^2=\sum_{Q<p\le B}\frac{\E\Var_-(F_p)}{V_p^2}\ll_c S.
\]
Doob's $L^2$ inequality bounds the expected squared maximum through $B$
by four times this terminal second moment. Let $B\to\infty$ by monotone
convergence. Cauchy--Schwarz gives $\E\sup_{R\ge Q}|M_R-1|\ll_c\sqrt S$.
Adding $\E D^*$ proves (1). All suprema are measurable since the process
changes only at primes.

\clearpage\section{Almost-sure convergence}
Let $Q_n=2^{n^2}$ and write $X_{Q,R}=F_{Q,R}/V_{Q,R}$.
Markov's inequality and (1) give, for every $\varepsilon>0$ and all large $n$,
\[
 \Prob\left(\sup_{R\ge Q_n}|X_{Q_n,R}-1|>\varepsilon\right)
 \ll_c \frac1{\varepsilon n^2}.
\]
The series converges. Borel--Cantelli and intersection over
$\varepsilon=1,1/2,1/3,\ldots$ give one event of probability one on which
the suprema tend to zero. Work on that event.

\sub{Fill the gaps.} Write $A=Q_n$, $B=Q_{n+1}$ and $A\le Q\le B$.
Set $F_{s,R}=V_{s,R}=1$ for $R<s$. For any $R\ge Q$, increasing the
lower cutoff removes restrictions, so both $F$ and $V$ increase. Consequently
\[
 X_{A,R}\frac{V_{A,R}}{V_{B,R}}
 \le X_{Q,R}\le
 X_{B,R}\frac{V_{B,R}}{V_{A,R}}.
\]
The ratio $V_{A,R}/V_{B,R}=V_{A,\min(R,B)}$ belongs to $[V_{A,B},1]$.
By (6), $V_{A,B}\to1$ since $\log A/\log B=n^2/(n+1)^2\to1$.
Both bounds therefore tend to one uniformly, including when $R<B$.
This proves the first almost-sure limit. Multiplying by
$V_{Q,R}(\log R/\log Q)^\kappa$, which tends to one uniformly by (6),
proves the second. \hfill$\square$

\raggedright\sub{Formalization and assistance.} The Lean 4
\href{https://github.com/zacn04/prime-grid-covering}{project} records the main
statements as \texttt{prime\_maximal}, \texttt{real\_maximal} and
\texttt{joint\_limits} in the namespace \texttt{PrimeGrid.General}.
AI tools were used extensively in developing the argument and producing
the Lean formalization. Most of the manuscript text was generated by AI. The formal verification
concerns the Lean statements. Section~3 gives a separate estimate for the grid average.

\end{document}